\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Superlinear state avoidance in binary synchronizing automata},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\res}[2]{[#1]_{#2}}
\newcommand{\bit}{\operatorname{bit}}
\title{Superlinear state avoidance in binary synchronizing automata}
\author{Nazeeh Abdul-Hadi}
\date{November 29, 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a complete, strongly connected, synchronizing binary automaton
on 20,481 states with a state that requires an avoiding word of length at least
43,531. This exceeds the conjectured bound of 40,960. An explicit infinite
family has single-state avoiding threshold $\Omega(n\log n)$ along its state
counts. The two letters rotate two cycles and read a designated portion of one
cycle. A bit constraint supplies an initial state that reaches the target for
each sufficiently short word. The lower bound follows from the transition
rule without enumerating words.
\end{abstract}

\section{The problem}

Write $Qw=\{xw:x\in Q\}$ for the full image of a word, with transitions
applied from left to right. A word \emph{avoids} $q$ if $q\notin Qw$.
In a strongly connected synchronizing automaton with at least two states,
a reset word followed by a path to a state other than $q$ avoids $q$.
The issue is the length of the shortest such word.

Kisielewicz, Kowalski and Szyku\l a conjectured that every state of a
strongly connected synchronizing $n$-state automaton can be avoided in at
most $2n-2$ letters \cite[Conjecture~5]{KKS}. Szyku\l a obtained the
upper bound $(n-2)(n-1)+2$ \cite[Corollary~5]{Szy18}.
Ferens, Szyku\l a and Vorel constructed binary examples attaining
$2n-3$ for all $n\ge7$ and asked whether a linear bound suffices
\cite[Theorem~4 and Section~5]{FSV}. The November 2026 revision of
Szyku\l a's survey lists the avoiding-threshold conjecture in
Section~2.2 \cite{Szy26}.

\begin{theorem}\label{thm:main}
There is a complete, strongly connected, synchronizing binary automaton on
$n=20{,}481$ states and a state $q$ such that every word avoiding $q$ has
length at least $43{,}531>2n-2=40{,}960$.
\end{theorem}

\begin{theorem}\label{thm:family}
For infinitely many $n$, a complete, strongly connected, synchronizing binary
automaton on $n$ states has a state of avoidance distance $\Omega(n\log n)$.
\end{theorem}

The argument has two parts. First we bound how many uses of a particular
range of positions can fit in a short word. Then, for each putative last
use, we choose one initial trajectory that survives the previous uses and
arrives at $q$. The initial trajectory may depend on the word, as the
definition of $q\in Qw$ permits.

\section{Two cycles and a gate}

For positive $d$ let $\res{x}{d}$ denote the least nonnegative residue.
Fix $K\ge2$ and a multiple $m$ of $2^K$ satisfying
\begin{equation}\label{eq:size}
 m\ \ge\ 2^K 3^{K-1}.
\end{equation}
Set $D=20m$ and $T=D-2m$. For $j\ge0$ put
$\bit_{K-1}(j)=\res{\lfloor j/2^{K-1}\rfloor}{2}$.
There are two cycles of states $O_i,G_i$, indexed modulo $D$,
and one additional state $q$. The clock letter $b$ fixes $q$ and increments
both indices. The gate letter $a$ is given by Table~\ref{tab:gate}.
All occurrences of $i$ in interval tests use $0\le i<D$. The $m$ states
$O_0,\ldots,O_{m-1}$ will be called the outer anchors.
\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Input & Condition & Output under $a$\\
\midrule
$q$ & always & $G_0$\\
$G_i$ & $i=T$ & $O_0$\\
$G_i$ & $i\ne T$ & $q$\\
$O_i$ & $i\notin[T,T+m)$ & $O_{\res{i}{m}}$\\
$O_{T+j}$ & $0\le j<m$, $\bit_{K-1}(j)=0$ & $q$\\
$O_{T+j}$ & $0\le j<m$, $\bit_{K-1}(j)=1$ & $O_{\res{2j}{m}}$\\
\bottomrule
\end{tabular}
\caption{Complete gate transition. Only the interval $[T,T+m)$
tests a bit.}\label{tab:gate}
\end{table}

\begin{lemma}\label{lem:sc}
The automaton is strongly connected and synchronizing.
\end{lemma}
\begin{proof}
Every $O_i$ can rotate to $O_T$ and use $a$ to reach $q$.
Every $G_i$ can rotate to $G_0$ and use $a$ to reach $q$.
From $q$, letter $a$ reaches $G_0$, and $b^T a$ then reaches $O_0$.
Rotations reach every point of either cycle.

Let $B=b^T a$, $C=b^{T+1}a$, and $U=\{q,G_0,O_0\}$.
The block $B$ cycles the three elements of $U$ in that order.
After an initial $a$, every state lies in $U$ or at an outer anchor $O_j$.
While successive $B$'s leave a trajectory outside $U$, they double its
index modulo $m$. After $K$ doublings the index is divisible by $2^K$,
since $2^K\mid m$. One further $B$ sends it to $q$. Thus $aB^{K+1}$
maps into $U$. Directly from the table, $UC=\{q,G_0\}$,
$\{q,G_0\}B=\{G_0,O_0\}$ and $\{G_0,O_0\}C=\{q\}$.
Here $\bit_{K-1}(1)=0$ since $K\ge2$. Hence $aB^{K+1}CBC$ resets.
\end{proof}

\section{The cost of reading the designated interval}

A word with at least one gate is an initial clock run and gate, followed
by blocks $b^t a$ and a trailing clock run. The initial clock run permutes
$Q$. The first gate has full image
\[
 R=\{q,G_0\}\cup\{O_j:0\le j<m\}.
\]
Indeed, the inputs $O_j$ outside the designated interval supply every
outer anchor, $G_0$ supplies $q$, and $q$ supplies $G_0$.
Trailing clocks preserve the presence of $q$.

For every subsequent block, let $u=\res{t}{D}$. An outer anchor can read
the interval only if
\begin{equation}\label{eq:long}
 T-m+1\ \le\ u\ \le\ T+m-1.
\end{equation}
Indeed its position is $\res{u+j}{D}$ for some $0\le j<m$, and
$[T,T+m)$ lies more than $m-1$ positions from either end of the cycle.
Call a block satisfying \eqref{eq:long} \emph{expensive}. It costs at least
$T-m+2=D-3m+2$ letters. Every other block rotates the outer anchors by
$\res{t}{m}$: reduction modulo $D$ has no effect modulo $m$.
A block with $u=T$ is \emph{active}. At an active block all outer anchors
read the designated interval. At any other block, $G_0$ goes to $q$.
Every block sends $q$ to $G_0$.

\section{A trajectory for the last active block}

Consider any sequence of blocks after the initial gate, ending with an
active block and containing at most $K$ expensive blocks in total. Start
a hypothetical trajectory at $O_x$, $0\le x<m$. On encountering the
designated interval at $T+j$, continue to $O_{\res{2j}{m}}$ regardless of
the bit. Everywhere else follow the actual outer rule. We shall choose $x$
so that this trajectory obeys the actual rule up to the last block and
then goes to $q$.

\begin{lemma}\label{lem:interval}
There is an interval of at least $2^K$ consecutive starting integers $x$
on which the list of earlier blocks reading the designated interval is
constant. If there are $s$ such earlier reads, the query indices at those
reads and at the final active block have the form
\begin{equation}\label{eq:affine}
 \res{2^i x+c_i}{m},\qquad i=0,\ldots,s,
\end{equation}
for constants $c_i$ independent of $x$ in that interval.
\end{lemma}
\begin{proof}
Begin with an interval of $2^K3^{K-1}$ starts. After processing $e$ earlier
expensive blocks retain an interval of length $2^K3^{K-1-e}$, with the
same history of reads. On a fixed history with $s$ reads the current
anchor index has the form $\res{2^s x+c}{m}$. This is initially true
with $s=0$. A rotation adds a constant; a read doubles the shifted
index. Since $T$ is a multiple of $m$, subtracting $T$ in a query only
changes this formula by a multiple of $m$.

At the next expensive block, the anchors that read the designated
interval form an interval of the cyclically ordered anchor indices.
The clock shift is absorbed into the constant of the affine expression
(or equivalently into the endpoints of the test). As $x$ runs over the
retained interval, the unreduced affine coordinate advances through
a span strictly smaller than $m$: its span is at most
\[
 2^s\bigl(2^K3^{K-1-e}-1\bigr)< m,
 \qquad s\le e.
\]
Membership in any fixed cyclic interval therefore changes at most twice.
Divide the retained interval into three consecutive equal pieces. If every
piece had nonconstant membership, there would be at least three changes
within the interval. Keep one piece of constant membership and apply its
appropriate update. This division is only needed for the at most $K-1$
expensive blocks preceding the last. The last block reads all anchors.
The affine exponent increases precisely at each earlier read, giving
\eqref{eq:affine}.
\end{proof}

\begin{lemma}\label{lem:bits}
For any constants in \eqref{eq:affine}, a starting integer in the retained
interval has bit $K-1$ equal to one at each earlier query and zero at the
last query.
\end{lemma}
\begin{proof}
Reduction modulo $m$ leaves the low $K$ bits unchanged. The interval
contains representatives of all residues modulo $2^K$. For exponent $i$,
bit $K-1$ of $2^i x+c_i$ depends only on $x$ modulo $2^{K-i}$.
With the lower bits fixed, toggling bit $K-1-i$ of $x$ toggles that
output bit, including when the addition produces a carry. Assign any
unused low bits first, then process $i=s,s-1,\ldots,0$.
Each assignment preserves all previously prescribed output bits. This
constructs the required residue of $x$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:family}]
After the initial gate the full image contains $q$ and $G_0$. We prove
that both remain present after every subsequent gate as long as at most
$K$ expensive blocks have occurred. A preceding $q$ always supplies
$G_0$. At a nonactive block the preceding $G_0$ supplies $q$. For an
active block, apply Lemmas~\ref{lem:interval} and~\ref{lem:bits} to the
entire sequence since the initial gate. The chosen $O_x$ was in $R$;
its actual trajectory stays on outer anchors at every earlier read and
goes to $q$ at this block. This argument can choose a different $x$
for each active block. Induction proves the assertion.

Thus an avoiding word has an initial gate and at least $K+1$ subsequent
expensive blocks. Its length is at least
\begin{equation}\label{eq:lower}
 1+(K+1)(D-3m+2).
\end{equation}
For $K=4$, $m=512$ satisfies \eqref{eq:size} since $16\cdot27=432$.
Then $D=10{,}240$, the state count is $2D+1=20{,}481$, and
\eqref{eq:lower} gives $1+5\cdot8{,}706=43{,}531$.

For every $K\ge2$ take $m=2^K3^{K-1}$ and $D=20m$.
The number of states is $n_K=40m+1$, and $K$ is of order $\log n_K$.
Every expensive block costs at least $17m+2$. Equation~\eqref{eq:lower}
gives the claimed $\Omega(n_K\log n_K)$ lower bound along this sequence.
In fact the order is exact for these examples: the reset word of
Lemma~\ref{lem:sc}, followed by $a$, avoids $q$ in
$(K+4)T+K+8=O(n_K\log n_K)$ letters. In the numerical instance this
gives the explicit upper bound $73{,}740$.
\end{proof}

\section{Reproducibility}
The transition rule in Table~\ref{tab:gate} determines every entry from
$K$ and $m$. The accompanying checker independently builds both transition
rows, checks reachability in both directions, applies a reset word, and
compares compressed block actions against actual transitions at every
phase. Lean~4.19.0 checks Theorem~\ref{thm:main} from the binary transition
table, including reachability, a reset word, and the lower bound for
arbitrary words. An independent acceptance module unfolds the exact
conjecture and checks its negation. Its axiom audit lists propositional
extensionality, classical choice and quotient soundness.
Theorem~\ref{thm:family} is proved above for variable $K$. The exact
shortest avoiding length of the displayed state remains undetermined.
The source, verifier and Lean~4.19.0 files are available in the
\href{https://github.com/nazeeh111/open-mathematics/tree/main/problems/05-state-avoidance}{research repository}.

\end{document}